\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[margin=26mm,top=22.5mm,bottom=21.5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array}
\usepackage{xcolor}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The equation x\string^2 + y\string^3 = z\string^13 and rational points on four twists of X(13)},pdfauthor={Zhong-Peng Zhou}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{comp}[theorem]{Computation}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\one}{\mathbf1}
\newcommand{\kk}{\overline{R}_7}
\newcommand{\im}{\operatorname{im}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\UU}{\mathcal U}
\newcommand{\GQ}{G_{\Q}}
\newcommand{\defeq}{\mathrel{\overset{\textnormal{\tiny def}}{=}}}

\newcommand{\fref}[1]{\texttt{#1}}
\newcommand{\lab}[1]{\textup{\texttt{#1}}}
\newcommand{\first}{\lab{96a2}}
\newcommand{\second}{\lab{864a1}}
\newcommand{\third}{\lab{864b1}}
\newcommand{\fourth}{\lab{864c1}}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  {\z@}{.8\linespacing\@plus.3\linespacing}{.3\linespacing}%
  {\normalfont\bfseries\raggedright}}
\makeatother
\title[Rational points on four twists of $X(13)$]{The equation $x^2+y^3=z^{13}$ and rational points\\
on four twists of $X(13)$}
\author{Zhong-Peng Zhou}
\email{zhouzhongpeng@westlake.edu.cn}
\date{}
\newcommand{\modelinfo}{}

\begin{document}

\begin{abstract}
We determine all rational points on the four twists of \(X(13)\) that occur in the modular approach to \(x^2+y^3=z^{13}\).
One has three rational points and the other three have one each.
This gives an unconditional proof that the only non-trivial primitive integer solutions are \((\pm3,-2,1)\).
On each of these genus-\(50\) curves we use modular units to sieve for rational points, construct a cuspidal subgroup of the Jacobian and evaluate the Kummer map for the dual of the quotient isogeny.
For this Kummer map, all classes obtained by dividing global points by powers of \(7\) over \(\Q_7\) already occur after one division.
A tangent calculation then proves uniqueness in each of six residue disks.
\end{abstract}
\maketitle

\section{Introduction}

For \(n\ge2\), an integer solution \((a,b,c)\) of \(x^2+y^3=z^n\) is \emph{primitive} if \(\gcd(a,b,c)=1\) and \emph{non-trivial} if \(abc\ne0\).
The triples \((\pm3,-2,1)\) solve the equation for every \(n\).
The primitive solutions are known for \(2\le n\le10\) \cite[\S1]{fns}, and \(n=12\) reduces to \(n=6\).
For \(n=11\), Freitas, Naskręcki and Stoll \cite[Theorem~1.4]{fns} proved under the generalized Riemann hypothesis that \((\pm3,-2,1)\) are the only non-trivial primitive solutions.
In this paper we determine all primitive solutions for \(n=13\) by an unconditional modular argument.

\begin{theorem}\label{thm:main}
The only non-trivial primitive integer solutions of \(x^2+y^3=z^{13}\) are \((3,-2,1)\) and \((-3,-2,1)\).
\end{theorem}

If one coordinate vanishes, the other two have absolute value~\(1\) by primitivity.
This gives \((0,1,1)\), \((0,-1,-1)\), \((\pm1,0,1)\) and \((\pm1,-1,0)\).

Our proof rests on a determination of rational points on four modular curves.
For an elliptic curve \(E/\Q\), let \(X_E(13)\) be the compactification of the curve parametrizing pairs \((E',\phi)\), where \(\phi:E[13]\to E'[13]\) is an isomorphism preserving the Weil pairing.
Write \(P_0=(E,\mathrm{id})\).
Freitas, Naskręcki and Stoll \cite[Lemma~8.2]{fns} associate to any non-trivial primitive solution a rational point on one such twist of \(X(13)\), with \(E\) among the four curves in Table~\ref{tab:reference-curves}.
We use their Cremona labels.

\begin{theorem}\label{thm:curves}
For \(E=\second,\third,\fourth\), we have \(X_E(13)(\Q)=\{P_0\}\).
For \(E=\first\), there are exactly two further rational points, induced by the two isogenies of degree four in Lemma~\ref{lem:centers}.
Their \(j\)-invariants are \(7301384/3\) and \(97336/81\).
\end{theorem}

In particular, for each of these \(E\), every elliptic curve over \(\Q\) whose \(13\)-torsion is symplectically isomorphic to \(E[13]\) as a Galois module is \(\Q\)-isogenous to \(E\).
We impose no conditions from the equation in proving Theorem~\ref{thm:curves}.
We invoke the modular reduction only in the final deduction of Theorem~\ref{thm:main}.

\smallskip
\noindent\textbf{Outline of the proof.}
Each of the fourteen lines \(i\subset E[13]\) gives a map to \(X_0(13)\simeq\mathbf P^1\) by retaining \(\phi(i)\).
Pull back a coordinate with a zero at the cusp of width one and a pole at the cusp of width \(13\), and call the resulting function \(t_i\).
At each cusp of \(X_E(13)\), one \(t_i\) has a zero of order \(13\) and the others have simple poles.
The orders of the ratios \(t_i/t_{i'}\) are therefore divisible by \(14\).
Although \(X_0(13)\) has genus zero \cite[\S9]{fns}, keeping all fourteen maps lets us exploit the factor \(7\) in two ways.

First, at a rational point \(P\) the fourteen values are the images of \(t_i(P)\) under the embeddings of the degree-\(14\) field of definition of \(i\).
In this field \(t_i(P)/t_i(P_0)\) is a unit times a rational number modulo seventh powers.
Testing this condition modulo \(49\) leaves seven possibilities across the four curves.
Recovering the marking modulo \(7\) rules out one of them by the Weil pairing and leaves six residue disks, each containing a known rational point \(P_*\) (Section~\ref{sec:mark}).

Second, dividing the divisors of the ratios by \(7\) gives classes that span a \(12\)-dimensional subspace \(W\) of \(J[7]\), where \(J\) is the Jacobian.
The same ratios compute the Kummer map for the dual of \(J\to J/W\).
A sum of automorphisms of \(X_E(13)\) yields a second isogeny \(J/W\to J\) whose \(7\)-primary kernel is Cartier dual to \(W\) (Section~\ref{sec:geom}).
Descent along these two isogenies relates the global Kummer image to the unit calculation (Section~\ref{sec:global}).

A congruence of fixed precision cannot distinguish \(P_*\) from an arbitrarily close point \(Q\).
Following Stoll~\cite{stoll}, we divide \([Q-P_*]\) in \(J(\Q_7)\) by a power of \(7\) determined by the distance to \(P_*\).
Even when \(Q\) is rational, the quotient need not be.
Proposition~\ref{prop:division} identifies exactly the additional Kummer classes that can arise from local division of global points.
Modulo the original image they form spaces of dimensions \(2,1,1,4\) in the order of Table~\ref{tab:reference-curves}, and all occur after one division by \(7\).
Computing the image of the tangent at \(P_*\) then excludes every other rational point in the disk (Section~\ref{sec:finish}).

\medskip
\noindent\textbf{Methodology.}
The author proposed using repeated local division near known rational points and directed the search for global constraints on the quotients.
Under the author's direction, OpenAI's ChatGPT\modelinfo{} developed the arguments for both theorems, including the isogeny construction and the analysis of the Kummer images.
It wrote the entire manuscript, including the proofs, and all accompanying code.
It also assisted with literature searches and references, analyzed computational output and produced pre-submission reviews of the proofs and programs.

\smallskip
\noindent\textbf{Computations and data availability.}
The programs in \texttt{checks/} and the outputs in \texttt{results/} are available in the computational supplement~\cite{code}.
We used Python~3.12.16 and PARI/GP~2.19.1 for the number field calculations and the finite computations at \(7\).
Running \verb|python run.py all --certify| from the repository root repeats the calculations, including the four class group certifications, and compares the outputs with the recorded values.

\section{Reduction to six residue disks at 7}\label{sec:mark}

\subsection{Marked elliptic curves at 7}\label{subsec:markings}

Fix an elliptic curve \(E\) in Table~\ref{tab:reference-curves}.
We first restrict the possible \(j\)-invariants of points on \(X_E(13)\) over \(\Q_7\).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Cremona label & \(f_E(x)\) & \(j(E)\) & \(\Delta_E\bmod 7\) & \(\#E(\F_7)\) & \(a_7(E)\) \\
\midrule
\first  & \(x^3+x^2-17x-33\) & \(140608/3\) & \(3\) & \(12\) & \(-4\) \\
\second & \(x^3-3x+6\)       & \(-216\)     & \(1\) & \(11\) & \(-3\) \\
\third  & \(x^3-24x+48\)     & \(-13824\)   & \(1\) & \(11\) & \(-3\) \\
\fourth & \(x^3+24x-16\)     & \(1536\)     & \(2\) & \(7\)  & \(1\)  \\
\bottomrule
\end{tabular}
\caption{The four curves \(E:y^2=f_E(x)\) have good reduction at \(7\), with \(a_7(E)=8-\#E(\F_7)\).}
\label{tab:reference-curves}
\end{table}

Over a field \(k\) of characteristic zero, \(Y_E(13)\) classifies pairs \((E',\phi)\) up to isomorphism, where \(E'/k\) is an elliptic curve and \(\phi:E[13]\xrightarrow{\sim}E'[13]\) preserves the Weil pairing and commutes with \(G_k=\operatorname{Gal}(\bar k/k)\).
This reverses the marking in \cite[\S4]{fns}.
Over \(\overline{\Q}\), a basis of \(E[13]\) identifies markings with bases of \(E'[13]\) having prescribed pairing.
The smooth compactification \(X\defeq X_E(13)\) is thus a twist of \(X(13)\).
The poles of \(j:(E',\phi)\mapsto j(E')\) are precisely the cusps.

For each prime \(q\ne2,3,13\) we use the same moduli problem over \(\Z_q\).
The discriminants of the models in Table~\ref{tab:reference-curves} have no prime factors other than \(2,3\), so \(E[13]\) extends to a finite étale group scheme.
On any elliptic curve over a \(\Z_q\)-scheme, the markings form a finite étale scheme over the base.
After an unramified extension splitting \(E[13]\), the pairing selects an open and closed part of the full level \(13\) moduli scheme.
The affine scheme and its universal elliptic curve descend, since a full marking has trivial stabilizer.
By \cite[Corollary~4.7.2 and Proposition~8.2.2]{km}, the resulting scheme \(\mathcal Y\) is smooth over \(\Z_q\) and its \(j\)-map is finite.

\begin{lemma}\label{lem:trace}
Every \(P\in X(\Q_7)\) is noncuspidal and comes from a marked elliptic curve with good reduction.
For \(E=\first,\second,\third,\fourth\), respectively, the possible residues of \(j(P)\) modulo \(7\) lie in
\[
    \{0,2\},\qquad \{1\},\qquad \{1\},\qquad \{0,3\}.
\]
If \(j(P)\equiv0\pmod7\), then \(j(P)\in7^3\Z_7\).
\end{lemma}
\begin{proof}
Suppose first that \(P=(E',\phi)\) and \(v_7(j(P))<0\).
Then \(E'\) is a quadratic twist, possibly trivial, of a Tate curve \(A/\Q_7\) with the same \(j\)-invariant \cite[Appendix~C, Theorem~14.1]{silverman-aec}.
Tate uniformization gives
\[
    0\longrightarrow\mu_{13}\longrightarrow A[13]\longrightarrow\Z/13\Z\longrightarrow0.
\]
An arithmetic Frobenius lift acts on the two factors by \(7\) and \(1\).
Twisting multiplies both eigenvalues by the same sign, so the marking forces \(a_7(E)\equiv\pm8\pmod{13}\), contrary to Table~\ref{tab:reference-curves}.
A rational cusp over \(\Q_7\) would give such points arbitrarily close to it, since \(j\) has a pole there and a local parameter identifies a neighborhood with an open ball.

Thus \(j(P)\in\Z_7\).
By properness of the finite map \(\mathcal Y\to\mathbf A^1_{\Z_7}\), \(P\) extends to a marked elliptic curve over \(\Z_7\).
Since \(2\) and \(3\) are units, we may write
\[
    E':\ y^2=x^3+3vx-2u,\qquad
    s=u^2+v^3\in\Z_7^\times,\qquad j(P)=1728v^3/s
\]
with \(u,v\in\Z_7\).
Here \(\Delta=-1728s\) is a unit, so \(j(P)\equiv0\pmod7\) implies \(7\mid v\) and \(7^3\mid j(P)\).

The marking gives \(a_7(E')\equiv a_7(E)\pmod{13}\), hence equality by the Hasse bound.
For the sieve we use only the weaker condition \(|a_7(E')|=|a_7(E)|\).
For the \(42\) pairs \(u,v\in\F_7\) with \(s\ne0\), the script \fref{trace\_check.py} in~\cite{code} counts points on the reduced cubic.
Grouping \(6v^3/s\) by \(|a_7(E')|\) gives
\[
    \begin{array}{c|cccccc}
        |a_7(E')| & 0 & 1 & 2 & 3 & 4 & 5\\ \hline
        6v^3/s & \{6\} & \{0,3\} & \{4,5\} & \{1\} & \{0,2\} & \{0\}.
    \end{array}
\]
The columns \(4,3,3,1\) give the stated sets.
\end{proof}

\subsection{The \texorpdfstring{\(X_0(13)\)}{X0(13)}-coordinate modulo seventh powers}\label{subsec:units}
Let \(P=(E',\phi)\in X(\Q)\) and \(P_0=(E,\mathrm{id})\).
To compare them, retain one cyclic subgroup of order \(13\).
For each of the fourteen lines \(i\in I\defeq\mathbf P(E[13])\), write \(K_i\) for its field of definition.
The open part of \(X_0(13)\) classifies elliptic curves with such a subgroup up to isomorphism.
Thus \((E',\phi)\mapsto(E',\phi(i))\) defines a map over \(K_i\), extending by properness to \(\pi_i:X_{K_i}\to X_0(13)_{K_i}\).
In the parametrization of \(X_0(13)\simeq\mathbf P^1\) in \cite[\S8.1]{fns}, set \(t\defeq v-1\).
Pulling back the formula for \(j\) gives
\begin{equation}\label{eq:j}
    t_i\defeq\pi_i^*t,\qquad j=F(t_i)/t_i,\qquad F(T)\defeq A_2(T)A_4(T)^3,
\end{equation}
where \(A_2(T)\defeq T^2+5T+13\) and \(A_4(T)\defeq T^4+7T^3+20T^2+19T+1\).

\begin{lemma}\label{lem:fiber}
Let \(E'\) have \(j\)-invariant \(u\) over an algebraically closed field of characteristic \(0\) or \(7\).
The map \(C\mapsto t(E',C)\) identifies the \(\operatorname{Aut}(E')\)-orbits on the lines in \(E'[13]\) with the distinct roots of \(G_u(T)\defeq F(T)-uT\).
If \(u\ne0,1728\), all fourteen roots are simple.
\end{lemma}
\begin{proof}
Over \(\Z_7\) the coarse moduli scheme \(Y_0(13)\) is finite over the affine \(j\)-line \cite[Theorem~3.7.1 and Proposition~8.2.2]{km}.
It is the quotient of the smooth scheme of ordered bases of the \(13\)-torsion by a line stabilizer in \(\mathrm{GL}_2(\F_{13})\) \cite[Corollary~4.7.2 and Lemma~8.1.5]{km}.
The stabilizer has order \(13\cdot12^2\), prime to \(7\), so taking invariants commutes with reduction.
Smoothness implies that the ring of functions on the scheme of bases is normal and \(7\)-torsion-free.
Its invariant ring shares both properties, so the quotient is normal with dense generic fiber.
It is therefore the normalization of the affine \(j\)-line in \(\Q_7(t)\).
As \(F\) is monic with \(F(0)=13\in\Z_7^\times\), the normal ring \(\Z_7[j,T]/(F(T)-jT)\simeq\Z_7[T,T^{-1}]\) is finite over \(\Z_7[j]\) and gives the same normalization.

The roots of \(G_u\) in either characteristic therefore parametrize isomorphism classes of pairs with invariant \(u\) \cite[Lemma~8.1.3.1]{km}.
Fixing \(E'\) leaves precisely the action of \(\operatorname{Aut}(E')\).
For \(u\ne0,1728\) this group is \(\{\pm1\}\) and fixes all fourteen lines.
\end{proof}

Fix \(i_0\in I\) and put \(j_0\defeq j(E)\), \(\alpha\defeq t_{i_0}(P_0)\) and \(K\defeq K_{i_0}\).
Since \(j_0\ne0,1728\), the values \(t_i(P_0)\) are distinct by Lemma~\ref{lem:fiber}.
As \(g(t_i)=t_{g i}\) for \(g\in\GQ\), the stabilizers of \(\alpha\) and \(i_0\) coincide, so \(K=\Q(\alpha)\).
For all four values of \(j_0\bmod83\) in Table~\ref{tab:field}, \fref{fields.gp} verifies that \(G_{j_0}\bmod83\) is irreducible.
In particular, Frobenius at \(83\) permutes the fourteen roots in a single cycle.
Thus \([K:\Q]=14\), with embeddings indexed by \(I\) via \(g|_K\mapsto g i_0\).
Complex conjugation inverts \(\mu_{13}\), so its determinant on \(E[13]\) is \(-1\) by the Weil pairing.
As an involution it has eigenvalues \(1,-1\) and fixes precisely the two eigenlines.
Thus \(K\) has two real embeddings and six conjugate pairs of nonreal embeddings.

Table~\ref{tab:field} records the residue degrees \(f_w\) or ramification indices \(e_w\) needed below for primes \(w\) of \(K\).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
\(E\) & \(j_0\bmod7\) & \(j_0\bmod83\) & \(f_w\) at \(2\) & \(f_w\) at \(3\) & \(f_w\) at \(7\) & \(e_w\) at \(13\) \\
\midrule
\first  & \(2\) & \(2\)  & \(1,2,2\) & \(1,1\)   & \(1,1,12\)    & \(1,13\) \\
\second & \(1\) & \(33\) & \(1,2,2\) & \(1,1,2\) & \(14\)        & \(14\)   \\
\third  & \(1\) & \(37\) & \(1,2,2\) & \(1,1,2\) & \(14\)        & \(1,13\) \\
\fourth & \(3\) & \(42\) & \(1,2,2\) & \(1,1,2\) & \(1,1,4,4,4\) & \(1,13\) \\
\bottomrule
\end{tabular}
\caption{In \(K=\Q(\alpha)\) the ramification indices at \(7\) and the residue degrees at \(13\) are all one.}
\label{tab:field}
\end{table}

For \(q=2,3\), the script \fref{fields.gp} factors \(q\OO_K\) using \texttt{idealprimedec} in PARI/GP.
Since \(j_0\not\equiv0,1728\pmod7\), \(G_{j_0}\bmod7\) is squarefree by Lemma~\ref{lem:fiber}.
Its factor degrees give the residue degrees at \(7\).
At \(13\), \(G_{j_0}\) is Eisenstein for \second.
For \first, \third\ and \fourth, take \((r,m)=(8,3),(3,1),(10,1)\), respectively.
The Newton polygon of \(G_{j_0}(T+r)\) has a horizontal side of length one and a side of length thirteen of slope \(-m/13\).
Each of the thirteen roots on the latter side has valuation \(m/13\), forcing ramification index \(13\) and hence a single factor of degree \(13\).

We will evaluate \(t_i\) on \(P-P_0\) and later on divisors representing points of the Jacobian.
By \eqref{eq:j}, all zeros and poles of \(t_i\) lie over \(j=\infty\), hence at cusps.
For a rational divisor \(D=\sum_Q n_Q Q\) supported away from the cusps, written over geometric points, put
\[
    t_i(D)\defeq\prod_Q t_i(Q)^{n_Q},\qquad t(D)\defeq t_{i_0}(D).
\]
Thus \(t(P-P_0)=t(P)/\alpha\), where \(t(Q)\) abbreviates \(t_{i_0}(Q)\) for \(Q\in X(\overline{\Q})\) away from the cusps.
Since \(g(t_i(D))=t_{g i}(D)\), the value \(t(D)\) lies in \(K^\times\).
At the geometric generic point the fourteen subgroups give distinct \(t_i\) by Lemma~\ref{lem:fiber}, so the \(t_i\) exhaust the roots of \(F(T)-jT\).
Their product is \(13\), so \(\Nm_{K/\Q}t(D)=\prod_i t_i(D)=13^{\deg D}\).

\begin{lemma}\label{lem:ideal}
For every rational divisor \(D\) of degree zero supported away from the cusps, there is an \(r_D\in\Q^\times\) such that \((t(D)/r_D)\) is the seventh power of a fractional ideal of \(K\).
\end{lemma}
\begin{proof}
Write \(s=t(D)\) and normalize \(v_w\) by \(v_w(q)=e_w\).
To take \(r_D=\prod_q q^{m_q}\) we need one integer \(m_q\) for each \(q\) such that
\[
    v_w(s)\equiv e_wm_q\pmod7\qquad(w\mid q).
\]
If \(s\) is a unit at every \(w\mid q\), we take \(m_q=0\).
This covers all but finitely many \(q\).

For \(q\ne13\), the key observation is valid over any valued extension of \(\Q_q\).
If \(F(x)=jx\), then
\begin{equation}\label{eq:val}
    v(x)=\max\{0,-v(j)\}+14\min\{0,v(x)\}.
\end{equation}
Indeed, the constant and leading terms of \(F\) give \(v(j)=-v(x)\) for \(v(x)>0\) and \(v(j)=13v(x)\) for \(v(x)<0\).
A unit \(x\) gives integral \(j\), with \(v(0)=+\infty\).

For each \(w\mid q\) choose an embedding \(\overline{\Q}\hookrightarrow\overline{\Q}_q\) inducing \(w\).
Extend \(v_w\) by \(e_wv_q\), where \(v_q(q)=1\), and put
\[
    a_q=\prod_{v_q(j(Q))<0}j(Q)^{-n_Q},\qquad
    b_w=\prod_{v_w(t(Q))<0}t(Q)^{n_Q}.
\]
Rationality of \(D\) and \(j\) makes the multiset of pairs \((j(Q),n_Q)\) independent of the embedding and stable under \(G_{\Q_q}\).
Thus \(a_q\in\Q_q^\times\) is independent of \(w\).
Similarly \(b_w\in K_w^\times\), since \(t_{i_0}\) is defined over \(K\).
Summing \eqref{eq:val} over \(D\) now gives
\[
    v_w(s)=e_wv_q(a_q)+14v_w(b_w).
\]
Both \(v_q(a_q)\) and \(v_w(b_w)\) are integers, so we can take \(m_q=v_q(a_q)\).

At \(13\), all residue degrees are one, so \(\sum_{w\mid13}v_w(s)=v_{13}(\Nm_{K/\Q}s)=0\).
For a single prime take \(m_{13}=0\).
Otherwise \((e_{w_1},e_{w_2})=(1,13)\) by Table~\ref{tab:field}, so taking \(m_{13}=v_{w_1}(s)\) gives \(v_{w_2}(s)=-m_{13}\equiv13m_{13}\pmod7\).
\end{proof}

To pass from ideals to elements we need \(\Cl(K)[7]=0\).
We will test the resulting unit condition at the primes above \(7\).
Since \(G_{j_0}\) is squarefree modulo \(7\), \(R_7\defeq\Z_7[T]/(G_{j_0})\) is a product of unramified discrete valuation rings.
Their fraction fields are the factors \(K_w\) of \(\Q_7[T]/(G_{j_0})\simeq K\otimes_\Q\Q_7\).
Thus, writing \(k_w\) for the residue field at \(w\), we have
\begin{equation}\label{eq:decomposition}
    R_7\simeq\prod_{w\mid7}\OO_{K_w},\qquad
    \kk\defeq R_7/7R_7\simeq\prod_{w\mid7}k_w.
\end{equation}
To detect seventh powers of local units, put \(q=\#k_w\) and define
\begin{equation}\label{eq:log}
    \ell_{K_w}:\OO_{K_w}^\times\to k_w,\qquad u\longmapsto(u^{q-1}-1)/7\bmod7.
\end{equation}
Expansion modulo \(49\) shows that \(\ell_{K_w}\) is a homomorphism to the additive group of \(k_w\) and that \(\ell_{K_w}(1+7a)=-\bar a\).
By the \(7\)-adic logarithm and \(7\nmid q-1\),
\[
    \ell_{K_w}(u)=0
    \iff u^{q-1}\in1+49\OO_{K_w}=(1+7\OO_{K_w})^7
    \iff u\in\OO_{K_w}^{\times7}.
\]
For an unramified extension \(L/K_w\) of degree \(m\) and \(u\in\OO_{K_w}^\times\), write \(u^{q-1}=1+7a\).
Then \(u^{q^m-1}=(1+7a)^{1+q+\cdots+q^{m-1}}\equiv1+7a\pmod{49}\), so \(\ell_L(u)=\ell_{K_w}(u)\).
Via \eqref{eq:decomposition} put \(\ell((u_w)_w)\defeq(\ell_{K_w}(u_w))_w\).
The diagonal units \(\Z_7^\times\) map onto \(\F_7\one\), where \(\one=(1)_{w\mid7}\), so the image of \(\OO_K^\times\Z_7^\times\) is
\[
    \UU\defeq\ell(\OO_K^\times)+\F_7\one\subseteq\kk.
\]

\begin{comp}\label{comp:units}
In all four fields \(\Cl(K)[7]=0\) and \(\ell:\OO_K^\times/\OO_K^{\times7}\to\kk\) is injective.
In the order of Table~\ref{tab:field}, the dimensions of \(\UU\) over \(\F_7\) are \(8,7,8,8\).
\end{comp}
\begin{proof}[Verification]
After clearing denominators in \(G_{j_0}\), we apply \texttt{polredbest} to obtain a defining polynomial \(f\) for \(K\).
The script \fref{bridge.gp} in~\cite{code} checks the change of generator by exact substitution and certifies the integral basis with \texttt{nfcertify}.
For each field, \fref{certify7.gp} sets \(b=\texttt{bnfinit}(f,1)\) and obtains \(1\) from \texttt{bnfcertify(b,1)}.
This certifies unconditionally that \(\Cl(K)\) is a quotient of the computed group \cite[entry for \texttt{bnfcertify}]{pari}.
The computed orders \(1,2,1,1\) are prime to \(7\), which suffices for \(\Cl(K)[7]=0\).

For the unit calculation take \(\varepsilon_1,\ldots,\varepsilon_7\) from \fref{UNITS} in \fref{uniform.py}.
Read each row \([d,c_0,\ldots,c_{13}]\) as \((\sum_i c_i\alpha^i)/d\).
The script \fref{independent/minors.gp} verifies that multiplication by each \(\varepsilon_i\) on \(K\) has integral characteristic polynomial with constant term \(\pm1\), so all seven are units.
Let \(H\) have columns \(\ell(\varepsilon_i)\) in the basis \(1,\bar\alpha,\ldots,\bar\alpha^{13}\) of \(\kk\).
The minors on the first seven rows are \(6,2,6,5\) modulo \(7\), in the order of Table~\ref{tab:field}.
Since \(K\) has signature \((2,6)\) and no nontrivial seventh roots of unity, Dirichlet's unit theorem gives \(\dim_{\F_7}(\OO_K^\times/\OO_K^{\times7})=7\).
The seven columns are therefore a basis of \(\ell(\OO_K^\times)\) and \(\ell\) is injective on the quotient.
Row reduction gives the stated dimensions of \(\UU\) as \(\operatorname{rank}(H\mid\one)\).
\end{proof}

\begin{cor}\label{cor:unit}
For every \(D\) as in Lemma~\ref{lem:ideal}, we can write
\begin{equation}\label{eq:unit}
    t(D)=r_D\varepsilon h^7,\qquad
    r_D\in\Q^\times,\quad \varepsilon\in\OO_K^\times,\quad h\in K^\times .
\end{equation}
In particular, every \(P\in X(\Q)\) satisfies
\begin{equation}\label{eq:sieve}
    \ell(t(P))-\ell(\alpha)\in\UU.
\end{equation}
\end{cor}
\begin{proof}
By Lemma~\ref{lem:ideal}, \((t(D)/r_D)=\mathfrak a^7\) for some fractional ideal \(\mathfrak a\).
The class of \(\mathfrak a\) lies in \(\Cl(K)[7]\), so Computation~\ref{comp:units} gives \(\mathfrak a=(h)\).
Thus \(t(D)/(r_Dh^7)\) is a unit, proving \eqref{eq:unit}.

For \(D=P-P_0\), both \(j\)-invariants are integral at \(7\) by Lemma~\ref{lem:trace}.
Since \(G_{j(P)}\) and \(G_{j_0}\) are monic with unit constant term \(13\), we have \(t(P),\alpha\in R_7^\times\).
Taking \(m_7=0\) in Lemma~\ref{lem:ideal} makes \(r_D\) and hence \(h\) units above \(7\).
Since \(\ell(h^7)=0\), applying \(\ell\) to \(t(P)/\alpha=r_D\varepsilon h^7\) gives \eqref{eq:sieve}.
\end{proof}

\subsection{The sieve at 7}\label{subsec:disks}

The test \eqref{eq:sieve} uses \(t(P)\bmod49\).
To distinguish residue disks we need the marking modulo \(7\).

\begin{lemma}\label{lem:good}
For every prime \(q\ne2,3,13\), the curve \(X\) has a smooth proper model over \(\Z_q\) on which the \(j\)-map is finite and is étale away from \(0,1728,\infty\).
\end{lemma}
\begin{proof}
The marking problem of Section~\ref{subsec:markings} is representable and finite étale over the moduli stack of elliptic curves.
The ring \(\Z_q\) is excellent and regular, and its fraction field has characteristic zero.
By \cite[(8.6.3) and Theorem~8.6.8(2)]{km}, the normalization of the projective \(j\)-line in the function field of \(X_{\Q_q}\) is finite over that line and smooth at the cusps.
Over the affine line it agrees with \(\mathcal Y\), since the latter is smooth over \(\Z_q\), finite over \(\Z_q[j]\) and has the same generic fiber.
The asserted étaleness follows from \cite[Corollary~8.4.5]{km} on the open set where \(j(j-1728)\) is invertible.
\end{proof}

For \(P_*\in X(\Q)\), define the residue disk
\[
    \mathcal D(P_*)\defeq\{Q\in X(\Q_7):\operatorname{red}_7 Q=\operatorname{red}_7 P_*\}.
\]
By Lemma~\ref{lem:trace}, the marking \(\phi\) extends over \(\Z_7\).
Retaining a line commutes with reduction, so for a fixed embedding \(\overline{\Q}\hookrightarrow\overline{\Q}_7\), Lemma~\ref{lem:fiber} gives
\[
    \overline{t_i(P)}=t(\overline{E'},\bar\phi(\bar i)).
\]

Each identity marking gives a center \(P_0\).
On \first\ the rational point of order two with \(x=-3\) gives a quotient of degree two.
Its multiplier \(2\) is a nonsquare modulo \(13\), so we compose with a second isogeny of degree two to obtain multiplier \(4\).

\begin{lemma}\label{lem:centers}
On \first, two isogenies of degree four induce rational points of \(X\) with \(j\)-invariants \(7301384/3\) and \(97336/81\).
\end{lemma}
\begin{proof}
Translating the root \(-3\) to zero gives \(y^2=x(x^2-8x+4)\).
On \(y^2=x(x^2+Ax+B)\), substitution shows that
\[
    (x,y)\longmapsto\bigl(x+A+B/x,\ y(1-B/x^2)\bigr)
\]
maps to the curve with coefficients \((-2A,A^2-4B)\).
The first coordinate has double poles at \(O\) and \((0,0)\) and no others.
The map sends \(O\) to \(O\), so it is an isogeny with kernel \(\langle(0,0)\rangle\).
The first quotient is
\[
    \mu_0:E\to E_1,\qquad E_1:\ y^2=x(x+4)(x+12),\qquad j(E_1)=21952/9.
\]
Repeating at \(-12\) and \(-4\) gives \((40,16)\) and \((-8,144)\), respectively, with the stated \(j\)-invariants.
Each composite \(\mu\) has Weil pairing multiplier \(4\) on \(E[13]\) \cite[\S4]{fns}, so \(2^{-1}\mu|_{E[13]}\) gives the required marking.
\end{proof}

As the kernels of the maps from \(E\) lie in \(E[4]\), they extend to finite étale subgroups over \(\Z_7\), and the quotient maps extend as well.
We keep \(\mu_0\) for comparison in the sieve.

\begin{table}[ht]\centering\small
\begin{tabular}{llrl}
\toprule
\(E\) & \(j(P_*)\) & \(j(P_*)\bmod49\) & Marking induced by\\
\midrule
\first &\(140608/3\)&9&identity\\
       &\(7301384/3\)&30&degree-four isogeny\\
       &\(97336/81\)&16&degree-four isogeny\\
\second&\(-216\)&29&identity\\
\third &\(-13824\)&43&identity\\
\fourth&\(1536\)&17&identity\\
\bottomrule
\end{tabular}
\caption{The six rational centers.}\label{tab:centers}
\end{table}

We next list the possible values of \(t(P)\bmod49\) at each \(w\mid7\).
When \(j(P)\equiv0\pmod7\), the roots of \(A_4\bmod7\) occur with multiplicity three in \(G_{j(P)}\bmod7\).

\begin{lemma}\label{lem:local-lifts}
Fix \(w\mid7\) and write \(j=j(P)\).
Then \(t(P)\bmod49\OO_{K_w}\) belongs to the following list, with the same digit \(h\in\F_7\) at every \(w\mid7\) since \(j\in\Q\).
\begin{enumerate}
\item[(i)] If \(j\not\equiv0\pmod7\), let \(j_1\) be the least positive residue of \(j_0\) modulo \(7\) and write \(j\equiv j_1+7h\pmod{49}\).
Take the unique lift of each root of \(G_{j_1}\) in \(k_w\) to a root of \(G_{j_1+7h}\) modulo \(49\).
\item[(ii)] If \(j\equiv0\pmod7\), then \(j\in7^3\Z_7\).
Put \(h\defeq j/7^3\bmod7\).
Take \(4,40\) and all \(\beta+7v\bmod49\) with \(\beta,v\in\OO_{K_w}\) satisfying
\[
    A_4(\beta)=0,\qquad
    A_2(\bar\beta)\bigl(A_4'(\bar\beta)\bar v\bigr)^3=h\bar\beta.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
In (i), Lemma~\ref{lem:trace} and Table~\ref{tab:field} give \(j\equiv j_1\pmod7\) with \(1\le j_1\le3\).
Since \(j_1\not\equiv0,1728\pmod7\), all roots are simple by Lemma~\ref{lem:fiber}.
More generally, let \(F(t_*)=j_*t_*\) with \(t_*\) a unit and \(F'(t_*)-j_*\) a unit.
For \(j\equiv j_*+7a\pmod{49}\), the unique root \(t\equiv t_*\pmod7\) of \(F(t)=jt\) satisfies
\begin{equation}\label{eq:step}
    t/t_*\equiv 1+7a(F'(t_*)-j_*)^{-1}\pmod{49}.
\end{equation}
Indeed, substituting \(t=t_*+7b\) gives \(b(F'(t_*)-j_*)\equiv at_*\pmod7\).
This proves (i) and gives the first-order formula used again in Section~\ref{sec:finish}.

In (ii), Lemma~\ref{lem:trace} gives \(j\in7^3\Z_7\).
Write \(t=t(P)\).
If \(A_4(t)\) is a unit, then \(A_2(t)A_4(t)^3=jt\) gives \(A_2(t)\equiv0\pmod{49}\).
The simple roots \(4,5\) of \(A_2\bmod7\) lift to \(4,40\) modulo \(49\).
If \(A_4(t)\) is a nonunit, then \(\bar t\) lifts uniquely to a root \(\beta\) of \(A_4\), since \(A_4\bmod7\) is irreducible and separable.
Write \(t=\beta+7v\).
Taylor expansion gives \(A_4(t)/7\equiv A_4'(\beta)v\pmod7\).
Dividing \(A_2(t)A_4(t)^3=jt\) by \(7^3\) and reducing modulo \(7\) gives the stated equation.
\end{proof}

\begin{comp}\label{comp:sieve}
For each twist and each case allowed by Lemma~\ref{lem:trace}, let \(\mathbf t=(t_w)_{w\mid7}\) range over the product of the lists in Lemma~\ref{lem:local-lifts} for a common \(h\in\F_7\).
In total, seven pairs \((h,\mathbf t)\) satisfy \(\ell(\mathbf t)-\ell(\alpha)\in\UU\).
In case \textup{(i)} there is one pair for each center \(P_*\) in Table~\ref{tab:centers}, with
\[
    j_1+7h\equiv j(P_*)\pmod{49},\qquad
    \bar{\mathbf t}=\overline{t(P_*)}\quad\text{in }\kk.
\]
The three reductions on \first\ are distinct.
In case \textup{(ii)} the only pair occurs on \first\ and corresponds to the intermediate quotient \(\mu_0:E\to E_1\) of Lemma~\ref{lem:centers}.
It satisfies
\[
    h=4,\qquad j(E_1)=21952/9\equiv4\cdot7^3\pmod{7^4},\qquad
    \bar{\mathbf t}=\overline{t(E_1,\mu_0(i_0))}.
\]
\end{comp}
\begin{proof}[Verification]
The script \fref{exterior\_data.gp} in~\cite{code} forms the local lists.
For each fixed \(h\) we take their full Cartesian product, without requiring distinct roots in different factors.
In case (i) each irreducible factor of degree \(d\mid f_w\) contributes all \(d\) roots.
For example, the degrees \(1,1,12\) on \first\ give \(7\cdot2^2\cdot14=392\) pairs.

In case (ii) each factor gives two lifts from \(A_2\).
In degrees \(4\) and \(12\), the four roots of \(A_4\) give four further lifts when \(h=0\).
For \(h\ne0\), the four values \(h\bar\beta/A_2(\bar\beta)\) are conjugate, so they give twelve lifts if they are cubes and none otherwise.
In \(\F_{7^{12}}\) all elements of \(\F_{7^4}^\times\) are cubes.
In \(\F_{7^4}\) exactly two nonzero values of \(h\) give cubes, since \(\F_7^\times\to\F_{7^4}^\times\) induces an isomorphism modulo cubes by \(1+7+7^2+7^3\equiv1\pmod3\).
Thus \first\ and \fourth\ give \(2^2(6+6\cdot14)=360\) and \(2^2(6^3+2\cdot14^3+4\cdot2^3)=22\,944\) pairs, respectively.

With \(M=(H\mid\one)\) as in Computation~\ref{comp:units}, the test is
\[
    \operatorname{rank}(M\mid\ell(\mathbf t)-\ell(\alpha))=\operatorname{rank}M.
\]
The script \fref{exterior\_check.py} compares the two logarithms in \(\kk/\UU\) using \eqref{eq:decomposition}.
Of the \(100\,724\) pairs tested, seven survive.
In case (i) we list the digits in the order of Table~\ref{tab:centers}.
A dash denotes a case excluded by Lemma~\ref{lem:trace}.
\[
\begin{array}{lrrrr}
    \toprule
    &\multicolumn{2}{c}{\text{Case (i)}}&\multicolumn{2}{c}{\text{Case (ii)}}\\
    \cmidrule(lr){2-3}\cmidrule(lr){4-5}
    E & \text{Tested} & h & \text{Tested} & h\\
    \midrule
    \first  &392&1,4,2&360&4\\
    \second &98&4&\text{---}&\text{---}\\
    \third  &98&6&\text{---}&\text{---}\\
    \fourth &76\,832&2&22\,944&\varnothing\\
    \bottomrule
\end{array}
\]

The identity marking gives \(\alpha\).
To identify the other targets on \first, choose a prime above \(13\) whose decomposition group fixes \(i_0\).
Such a choice is possible by transitivity and the orbit lengths \(1,13\) in Table~\ref{tab:field}.
This group lies in \(G_K\) and fixes no other line.
Each isogeny \(\mu:E\to A\) in Lemma~\ref{lem:centers} has degree prime to \(13\) and identifies the two sets of lines equivariantly.
Since \(j(A)\ne0,1728\), Lemma~\ref{lem:fiber} shows that \(t(A,\mu(i_0))\) is the unique root of \(G_{j(A)}\) in \(K\).
Thus exact substitution in \(G_{j(A)}\) identifies the three coordinates stored in \fref{EXTRA} in \fref{uniform.py}.
Comparing their reductions and that of \(\alpha\) with the surviving tuples gives the stated matches.
\end{proof}

\begin{prop}\label{prop:exterior}
Every point of \(X(\Q)\) lies in one of the residue disks in Table~\ref{tab:centers} for its label, and these disks are pairwise disjoint.
\end{prop}
\begin{proof}
By Corollary~\ref{cor:unit} and Computation~\ref{comp:sieve}, the reduction of \(t(P)\) in \(\kk\) agrees with that of a center or of the intermediate quotient.
We must recover the marking from this equality and rule out the intermediate quotient.
By \eqref{eq:j}, \(E'\) and the comparison curve have the same \(j\)-invariant modulo \(7\), so we may identify their reductions over \(\overline{\F}_7\) with one curve \(A\).
Write \(\iota\) for the reduced marking of the center or the map induced by \(\mu_0\) on \(13\)-torsion.

As \(7\) is unramified, the embeddings of \(K\) induce all fourteen maps \(\kk\to\overline{\F}_7\).
Applying them to the equality in \(\kk\) gives
\[
    t(A,\bar\phi(\bar i))=t(A,\iota(\bar i))\qquad(i\in I).
\]
For each \(i\), Lemma~\ref{lem:fiber} gives a \(u_i\in\operatorname{Aut}(A)\) with \(\bar\phi(\bar i)=u_i\iota(\bar i)\).
As \(\operatorname{Aut}(A)/\{\pm1\}\) has order at most three in characteristic \(7\), one \(u\) works on at least five lines, even at \(j=0\).
Two projective transformations agreeing on three lines coincide, so \(\bar\phi=\lambda u\iota\) for some \(\lambda\in\F_{13}^\times\).

Since \(u\) preserves the Weil pairing, the intermediate quotient would give \(2\lambda^2=1\), impossible in \(\F_{13}\).
For a center, \(\lambda^2=1\), so \(\lambda u\) identifies the two marked reductions over \(\overline{\F}_7\).
A full marking has trivial stabilizer, so this isomorphism is unique and descends to \(\F_7\).
Thus \(P\in\mathcal D(P_*)\).
The three disks on \first\ are distinct by Computation~\ref{comp:sieve}.
\end{proof}

\section{Cuspidal divisors and isogenies}\label{sec:geom}

Let \(X=X_E(13)\) and \(J\defeq\Jac(X)\).
For now we allow any elliptic curve \(E/\Q\) with good reduction at \(7\).
The functions \(t_i\) of \eqref{eq:j} still have product \(13\) by the argument at the geometric generic point.
We construct isogenies \(J\to J/W\to J\) using the divisors of \(t_i/t_{i'}\).
The same ratios detect lifting through the second isogeny after \(7\)-adic completion.

\subsection{A cuspidal subgroup of \texorpdfstring{\(J[7]\)}{J[7]}}

Under complex uniformization the \(j\)-map corresponds to reduction of \(\PSL_2(\Z)\) modulo \(13\).
Its geometric Galois group is
\[
    G\defeq\mathrm{SL}(E[13])/\{\pm1\}\simeq\PSL_2(\F_{13}),\qquad |G|=1092.
\]
The only branch values are \(1728,0,\infty\), with inertia groups of orders \(2,3,13\), respectively.
An element \(g\in G\) sends \(\phi\) to \(\phi\circ g^{-1}\) and acts on \(J\) by pushforward.
Thus \(t_{gi}(gP)=t_i(P)\), and \(\GQ\) acts on \(G\) by conjugation through its projective action on \(E[13]\).

Fix \(i_0\in I\) and let \(D_i\) be the sum of the distinct zeros of \(t_i\).
Put \(D_*=\sum_iD_i\), \(\alpha_i=t_i(P_0)\) and \(f_{ii'}=t_i/t_{i'}\) for \(i\ne i'\).

\begin{lemma}\label{lem:cusps}
The \(D_i\) have degree six and their supports partition the cusps.
We have
\begin{equation}\label{eq:div}
    \Div(t_i)=14D_i-D_*,\qquad \Div(f_{ii'})=7\cdot 2(D_i-D_{i'}).
\end{equation}
Let \(L\) be a field of characteristic zero over which all the lines are defined.
Evaluation of \(f_{ii'}\) modulo seventh powers extends to divisor classes on \(X_L\).
For \(n\in\Z^I\), put
\[
    z_i\defeq 2[D_i-6P_0],\qquad z(n)\defeq\sum_r n_rz_r,\qquad k\defeq\sum_r n_r.
\]
Then
\begin{equation}\label{eq:cusp-pair}
    f_{ii'}(z(n))=
    \left(13^{n_i-n_{i'}}(\alpha_{i'}/\alpha_i)^k\right)^{12}
    \quad\text{in }L^\times/L^{\times7}.
\end{equation}
\end{lemma}
\begin{proof}
At a cusp, \(j\) has a pole of order \(13\).
The poles of \(F(T)/T\) at \(0,\infty\) have orders \(1,13\), respectively, so each \(t_i\) has a zero of order \(13\) or a simple pole there.
If \(m\) of the \(t_i\) vanish, then \(\prod_i t_i=13\) gives \(13m-(14-m)=0\), hence \(m=1\).
This proves \eqref{eq:div}, as there are no other zeros or poles by \eqref{eq:j}.
Also \(13\deg D_i=\deg t_i=\deg(j)/14=78\).

To evaluate \(f=f_{ii'}\) even at its zeros and poles, write \(f=\pi_Q^{m_Q}u_Q\) at each closed point \(Q\) of \(X_L\), with \(\pi_Q\) a uniformizer and \(u_Q\) a unit.
Since \(14\mid m_Q\), the class of \(u_Q(Q)\) modulo seventh powers is independent of \(\pi_Q\).
For \(D=\sum_Q n_QQ\), set
\[
    f(D)\defeq\prod_Q\Nm_{L(Q)/L}(u_Q(Q))^{n_Q}
    \quad\text{in }L^\times/L^{\times7},
\]
where \(L(Q)\) is the residue field.
If \(D=\Div(g)\), write \(g=\pi_Q^{n_Q}v_Q\) locally.
The signs \((-1)^{m_Qn_Q}\) in the tame symbols are all \(1\), so Weil reciprocity gives
\[
    f(\Div(g))=\prod_Q\Nm_{L(Q)/L}(v_Q(Q))^{m_Q}=1
    \quad\text{in }L^\times/L^{\times7}.
\]

At \(Q\in\operatorname{supp}(D_i)\), take \(\pi_Q=1/t_{i'}\).
Here \(m_Q=14\), and \eqref{eq:j} gives
\[
    u_Q=ft_{i'}^{14}=(jt_i)\frac{t_{i'}^{13}}{j}
       =F(t_i)\frac{t_{i'}^{14}}{F(t_{i'})}.
\]
The last fraction takes the value \(1\) at \(Q\) since \(F\) is monic of degree \(14\) and \(t_{i'}\) has a pole.
Thus \(u_Q(Q)=F(0)=13\).
Interchanging \(i,i'\) and taking the reciprocal gives \(13^{-1}\) along \(D_{i'}\) with uniformizer \(1/t_i\).
At every other cusp, \(t_i^{13}/j\) and \(t_{i'}^{13}/j\) both take the value \(1\), so \(f(Q)^{13}=1\) and \(f(Q)=(f(Q)^2)^7\).
Taking norms and using \(\deg D_r=6\) gives
\[
    f(D_i)=13^6,\qquad f(D_{i'})=13^{-6},\qquad
    f(D_r)=1\quad(r\ne i,i')
\]
modulo seventh powers.
Substitution in \(f(z(n))=\prod_r f(D_r)^{2n_r}f(P_0)^{-12k}\) gives \eqref{eq:cusp-pair}.
\end{proof}

\begin{prop}\label{prop:W}
Let \((e_i)_{i\in I}\) be the standard basis of \(M\defeq\F_7^I\), and put
\[
    \one\defeq\sum_{i\in I}e_i,\qquad
    V\defeq\left\{(a_i)_{i\in I}\in M:\sum_{i\in I}a_i=0\right\}.
\]
Since \(\#I=14\), we have \(\one\in V\), and \(W\defeq V/\F_7\one\) has dimension \(12\).
For \(i,i'\in I\), put \(w_{ii'}\defeq z_i-z_{i'}=2[D_i-D_{i'}]\).
There is a \(\GQ\)- and \(G\)-equivariant embedding
\[
    W\hookrightarrow J[7],\qquad
    \overline{e_i-e_{i'}}\longmapsto w_{ii'},
\]
where the bar denotes the image in \(W\).
\end{prop}
\begin{proof}
By \eqref{eq:div}, \(7w_{ii'}=0\), so we may define
\[
    \Phi:V\longrightarrow J[7],\qquad
    \Phi(a)\defeq\sum_i a_iw_{ii_0}.
\]
The differences \(e_i-e_{i'}\) span \(V\) and map to \(w_{ii'}\).
Both actions permute the \(D_i\) as they permute the lines, so \(\Phi\) is equivariant.
Also \(\Phi(\one)=2[D_*-14D_{i_0}]=0\) by \eqref{eq:div}.

To rule out further relations, take \(a\in\ker\Phi\) and lift it to \(n\in\Z^I\) with \(\sum_i n_i=0\), choosing \(n_{i_0}\) last.
Then \(D\defeq 2\sum_i n_iD_i\) satisfies
\[
    [D]=z(n)=\sum_i n_iw_{ii_0}=\Phi(a)=0.
\]
Take \(L=\Q_7(E[13])\), unramified over \(\Q_7\) by good reduction of \(E\) at \(7\).
The unique function on \(X_{\overline L}\) with divisor \(D\) and value \(1\) at \(P_0\) is defined over \(L\), since both conditions are Galois invariant.
Thus \eqref{eq:cusp-pair} with \(k=0\) gives
\[
    1=f_{ii'}(D)=13^{12(n_i-n_{i'})}
    \quad\text{in }L^\times/L^{\times7}\qquad(i\ne i').
\]
By \eqref{eq:log} and compatibility with unramified extensions, \(\ell_L(13)=\ell_{\Q_7}(13)=2\).
Applying \(\ell_L\) gives \(24(n_i-n_{i'})=0\) in \(\F_7\), so \(a\in\F_7\one\).
\end{proof}

\subsection{Factoring an isogeny through \texorpdfstring{\(J/W\)}{J/W}}

Let \(\varphi:J\to C\defeq J/W\) be the quotient isogeny.
We seek an isogeny \(\psi:C\to J\) with \(7\)-primary kernel isomorphic to the Cartier dual \(W^D\defeq\operatorname{Hom}(W,\mu_7)\).
Since \(|W|=|W^D|=7^{12}\), we need \(v_7(\deg(\psi\varphi))=24\).
We construct it from a class sum in \(\Z[G]\).

\begin{lemma}\label{lem:Z}
Let \(\mathcal C\) be any conjugacy class of elements of order seven in \(G\) and put \(S\defeq\sum_{g\in\mathcal C}g\).
Then \(Z\defeq S+[26]\) is an isogeny over \(\Q\) of degree \(2^{28}7^{24}13^{100}\).
It annihilates \(W\) and is self-adjoint for the canonical principal polarization \(\lambda_J:J\to J^\vee\).
\end{lemma}
\begin{proof}
Fix \(s\in\mathcal C\) and put \(A=\langle s\rangle\).
The unique lift of \(s\) of order seven in \(\mathrm{SL}_2(\F_{13})\) has eigenvalues \(\xi,\xi^{-1}\) for a primitive seventh root \(\xi\in\F_{13^2}\).
Its centralizer in \(\mathrm{GL}_2(\F_{13})\) is \(\F_{13^2}^\times\), on which the determinant is the surjective norm.
Thus a conjugating matrix can always be chosen of determinant one, and the centralizer in \(\mathrm{SL}_2(\F_{13})\) has order \(14\).
By uniqueness of the lift, \(|C_G(s)|=7\).
The same argument applies to every nonidentity power of \(s\).
These classes are stable under \(\PGL_2(\F_{13})\) and have size \(1092/7=156\).
Comparison of eigenvalues shows that the class of \(s^a\) meets \(A\) in \(\{s^a,s^{-a}\}\).
Since \(A\) is a Sylow subgroup, this gives all three classes of elements of order seven.

In particular, \(\mathcal C\) is Galois stable and closed under inversion.
Curve automorphisms preserve \(\lambda_J\), so their adjoints are their inverses.
Thus \(Z\) is rational and self-adjoint.
The line stabilizer \(G_i\) has order \(78\), so no element of \(\mathcal C\) fixes a line.
Identifying \(i\) with \(\infty\) on \(\mathbf P^1(\F_{13})\), we see that \(G_i\) contains the translations and acts transitively on the other thirteen lines.
Conjugating by \(G_i\) shows that exactly \(156/13=12\) elements of \(\mathcal C\) send \(i\) to each \(i'\ne i\).
Thus \(Se_i=12(\one-e_i)\) on \(M\), so \(Z\) acts by \(26-12=14\) on \(V\) and kills \(W\).

It remains to compute the determinant of \(Z\) on \(H=H_1(X(\mathbf C),\mathbf C)\).
The inertia orders \(2,3,13\) show that \(A\) acts freely, so Riemann--Hurwitz gives
\[
    2g(X)-2=1092(1-1/2-1/3-1/13)=98,\qquad g(X/A)=8.
\]
Thus \(\dim J=50\) and \(\dim H=100\).
For a subgroup \(B\subseteq G\), pullback and norm on Jacobians identify \(H^B\) with \(H_1((X/B)(\mathbf C),\mathbf C)\).
In particular, \(\dim H^A=16\), whereas \(H^{G_i}=0\) since \(X/G_i\simeq X_0(13)\) via \(\pi_i\) over \(\mathbf C\).
The action of \(s\) preserves rational homology, so each primitive seventh root occurs with multiplicity \((100-16)/6=14\).

By Schur's lemma and the trace, \(S\) acts on an irreducible complex representation of character \(\chi\) by \(156\chi(s)/\chi(1)\).
We need only the characters nonzero at \(s\).
The permutation character \(d=\Ind_{G_i}^G1\) satisfies \(\langle d,d\rangle=2\) by double transitivity, so \(d-1\) is irreducible.
Fix a primitive seventh root \(\zeta\in\mathbf C\), put \(c_b=\zeta^b+\zeta^{-b}\), and define \(\theta_a\) on \(A\) by \(\theta_a(s)=\zeta^a\).
For \(a=1,2,3\), the virtual character \(h_a\defeq\Ind_A^G(1-\theta_a)\) vanishes off the three classes of elements of order seven.
Since \(|C_G(s^b)|=7\) and the class of \(s^b\) meets \(A\) in \(s^{\pm b}\), the induction formula gives \(h_a(s^b)=2-c_{ab}\) for \(1\le b\le6\).
Thus \(h_a|_A=2-\theta_a-\theta_a^{-1}\).
By Frobenius reciprocity and \(d(s^b)=0\) for \(1\le b\le6\),
\[
    \langle h_a,h_a\rangle=\langle1-\theta_a,2-\theta_a-\theta_a^{-1}\rangle_A=3,\qquad
    \langle h_a,1\rangle=1,\qquad \langle h_a,d\rangle=0.
\]
Removing the components along \(1\) and \(d-1\) leaves \(\chi_a\defeq h_a-1+(d-1)\), a virtual character of squared norm \(3-1-1=1\) and degree \(12\).
Hence \(\chi_a\) is irreducible.
The values \(\chi_a(s)=-c_a\) are distinct.
Since \(\sum_{a=1}^3 c_a^2=6+\sum_{b=1}^6\zeta^b=5\), column orthogonality gives
\[
    \sum_{\chi\ \mathrm{irreducible}}|\chi(s)|^2
    =|C_G(s)|=7=1^2+(-1)^2+\sum_{a=1}^3 c_a^2.
\]
This accounts for every irreducible character nonzero at \(s\).

As \(H^{G_i}=0\), neither constituent of \(d\) occurs in \(H\).
Writing \(\chi_H\) for the character of \(H\), we obtain
\[
    \langle\chi_H,\chi_a\rangle_G
    =\langle\chi_H,h_a\rangle_G
    =\langle\chi_H|_A,1-\theta_a\rangle_A
    =16-14=2.
\]
Hence \(S\) has eigenvalues \(-13c_a\) of multiplicity \(24\) each and zero of multiplicity \(28\).
The reason for adding \(26\) is the factorization \(26-13c_a=13(1-\zeta^a)(1-\zeta^{-a})\).
Since \(\prod_{b=1}^6(1-\zeta^b)=7\), we have
\[
    \det(Z\mid H)=26^{28}\prod_{a=1}^3\bigl(13(2-c_a)\bigr)^{24}
    =2^{28}7^{24}13^{100}.
\]
The integral homology of \(X(\mathbf C)\) is the period lattice of \(J\), so this nonzero determinant proves that \(Z\) is an isogeny of the stated degree.
\end{proof}

Fix one such class \(\mathcal C\) and the corresponding \(Z\).

\begin{prop}\label{prop:isog}
There is a unique isogeny \(\psi:C\to J\) over \(\Q\) such that
\begin{equation}\label{eq:isog}
    J\xrightarrow{\varphi}C\xrightarrow{\psi}J,\qquad \psi\varphi=Z.
\end{equation}
Let \(\widehat\varphi:C^\vee\to J^\vee\) be the dual isogeny.
There is an isogeny \(\beta:C\to C^\vee\) over \(\Q\) of degree prime to \(7\) satisfying \(\widehat\varphi\beta=\lambda_J\psi\).
Its restriction identifies \((\ker\psi)[7^\infty]\) with \(\ker\widehat\varphi=W^D\).
\end{prop}
\begin{proof}
Since \(Z(W)=0\), the quotient property gives \eqref{eq:isog}.
To construct \(\beta\), it suffices to show that \(T\defeq\widehat\psi\lambda_J:J\to C^\vee\) kills \(W\).
Indeed, self-adjointness gives \(\widehat\varphi T=Z^\vee\lambda_J=\lambda_J Z\).
In particular \(T(W)\subseteq\ker\widehat\varphi=W^D\) by duality for isogenies \cite[proof of Proposition~6.14]{bps}.

Good reduction of \(E\) at \(7\) makes inertia \(I_7\) act trivially on \(E[13]\) and hence on \(W\).
As \(T\) is defined over \(\Q\) and \(\Q_7(\mu_7)/\Q_7\) is totally ramified of degree six,
\[
    T(W)\subseteq(W^D)^{I_7}=\operatorname{Hom}(W,\mu_7^{I_7})=0.
\]
Thus \(T=\beta\varphi\) for an isogeny \(\beta:C\to C^\vee\) over \(\Q\).
Cancelling \(\varphi\) in \(\widehat\varphi\beta\varphi=\lambda_J\psi\varphi\) gives
\[
    \widehat\varphi\beta=\lambda_J\psi,\qquad
    \deg\beta=\deg\psi/\deg\varphi=\deg Z/|W|^2=2^{28}13^{100}.
\]
Hence \(\beta\) maps \((\ker\psi)[7^\infty]\) injectively into \(W^D\).
Both groups have order \(7^{12}\), since \(v_7(\deg\psi)=24-12=12\).
\end{proof}

\noindent\textbf{Change of marking.}
Propositions~\ref{prop:W} and~\ref{prop:isog} hold for any \(E/\Q\).
Only injectivity of the cuspidal map and \(T(W)=0\) used good reduction at \(7\), and both are geometric assertions.
Over \(\overline{\Q}\), identify \(E[13]\) symplectically with \(E'[13]\) for a curve \(E'\) with good reduction at \(7\).
The induced isomorphism \(F_J:J\to J'\) transports the classes \([D_i-D_{i'}]\), the class sum and the principal polarization.
It therefore identifies the two cuspidal maps and induces \(F_C:C\to C'\) with \(\psi' F_C=F_J\psi\).
Thus \(T=F_C^\vee T' F_J\), so \(T(W)=0\).
The factorizations over \(\Q\) follow as before from the quotient property.

\section{Isogeny descent}\label{sec:global}

We return to the four curves in Table~\ref{tab:reference-curves}.
To control local division we need two facts about \(J\xrightarrow{\varphi} C\xrightarrow{\psi} J\).
The quotient \(C(\Q)/\varphi J(\Q)\) is cyclic of order seven, with an explicit generator (Proposition~\ref{prop:first}).
After \(7\)-adic completion, a global point lifts through \(\psi\) if it lifts at \(7\) (Proposition~\ref{prop:second}).

For an abelian variety \(B/k\) write \(\widehat{B(k)}=\varprojlim_n B(k)/7^nB(k)\).
For a number field \(k\), this is \(B(k)\otimes_\Z\Z_7\) by Mordell--Weil.
For \(k/\Q_7\) finite, the compact group \(B(k)\) has an open subgroup isomorphic to \(\Z_7^{[k:\Q_7]\dim B}\) by the formal logarithm \cite[\S3, before (3.2)]{stoll}.
Completion projects onto its pro-\(7\) factor, with finite kernel of order prime to \(7\).
By flatness of \(\Z_7\) over \(\Z\) in the first case and primary decomposition in the second, an isogeny \(f:B\to B'\) satisfies
\[
    \ker\bigl(f:\widehat{B(k)}\to\widehat{B'(k)}\bigr)=(\ker f)(k)[7^\infty].
\]

To test lifting through \(\psi\), use the Kummer map for \(\widehat\varphi\).
Its kernel \(\widehat\varphi C^\vee(k)\) contains \(7J^\vee(k)\) since \(7W^D=0\), so it factors modulo \(7\) and extends to the completion.
By Proposition~\ref{prop:isog}, \(\lambda_J\psi=\widehat\varphi\beta\) with \(\beta\) of degree prime to \(7\), hence invertible on completions.
Pulling back by \(\lambda_J\) gives
\begin{equation}\label{eq:d}
    d_k=\delta_{\widehat\varphi}\circ\lambda_J:
    \widehat{J(k)}\longrightarrow H^1(k,W^D),\qquad
    \ker d_k=\psi\widehat{C(k)}.
\end{equation}

\subsection{The global Kummer image for \texorpdfstring{\(\varphi\)}{phi}}

Let \(\delta_\varphi:C(\Q)\to H^1(\Q,W)\) be the Kummer map and \(\delta_{\varphi,q}:C(\Q_q)\to H^1(\Q_q,W)\) its local analogue at a prime \(q\).
We first determine where the classes in \(\im\delta_\varphi\) can ramify.
At \(7\), where the residue characteristic divides \(\deg\varphi\), we need to check that reduction is injective on \(W\).
The same calculation will allow us to divide by \(7\) in Section~\ref{sec:finish}.

By Lemma~\ref{lem:good}, \(J\) has good reduction at \(7\).
Let \(\mathcal J/\Z_7\) be its abelian scheme.
For a finite unramified extension \(L/\Q_7\) and \(r\ge1\), put
\[
    J_r(L)\defeq\ker\bigl(\mathcal J(\OO_L)
    \longrightarrow\mathcal J(\OO_L/7^r\OO_L)\bigr).
\]

\begin{lemma}\label{lem:formal}
For any integral formal parameters \(Y\) at the identity of \(\mathcal J\), we have
\begin{equation}\label{eq:formal}
    [7]:J_r(L)\xrightarrow{\sim}J_{r+1}(L),\qquad
    Y([7]x)\equiv7Y(x)\pmod{7^{r+2}}
    \quad(x\in J_r(L)).
\end{equation}
\end{lemma}
\begin{proof}
Write the formal group law as \(U+V+B(U,V)+O(3)\), where \(B\) is bilinear.
Repeated addition gives
\[
    [7](Y)=7Y+\tbinom72 B(Y,Y)+O(3).
\]
For \(Y=Y(x)\in(7^r\OO_L)^{\dim J}\), the last two terms are divisible by \(7^{2r+1}\) and \(7^{3r}\), respectively, and both exponents are at least \(r+2\).
In the coordinates \(Y/7^r\bmod 7\) on \(J_r(L)/J_{r+1}(L)\), multiplication by \(7\) therefore induces the identity from each successive quotient to the next.
The filtrations are complete and separated, giving the isomorphism in \eqref{eq:formal}.
\end{proof}

\begin{cor}\label{cor:unramified}
For each prime \(q\ne2,3,13\), the local Kummer map \(\delta_{\varphi,q}\) has unramified image, i.e.,
\[
    \delta_{\varphi,q}\bigl(C(\Q_q)\bigr)\subseteq
    \ker\bigl(H^1(\Q_q,W)\longrightarrow H^1(I_q,W)\bigr),
\]
where \(I_q\subset G_{\Q_q}\) is the inertia subgroup.
\end{cor}
\begin{proof}
The Jacobian has good reduction by Lemma~\ref{lem:good}.
For \(q\ne7\) reduction is injective on \(J[7]\).
For \(q=7\), \(L=\Q_7(E[13])\) is unramified, \(W\subseteq J(L)[7]\) by Proposition~\ref{prop:W} and \(J_1(L)[7]=0\) by Lemma~\ref{lem:formal}.
Thus reduction is always injective on \(W\).

Given \(P\in C(\Q_q)\), choose \(T\in J(\overline{\Q}_q)\) with \(\varphi T=P\).
For \(\sigma\in I_q\), the point \(\sigma T-T\) lies in \(W\) since \(\varphi(\sigma T-T)=\sigma P-P=0\).
It reduces to zero because inertia acts trivially on the residue field.
By injectivity, the Kummer cocycle \(\sigma\mapsto\sigma T-T\) vanishes on \(I_q\).
\end{proof}

\begin{prop}\label{prop:first}
The point \(y\defeq\varphi z_i\) is independent of \(i\) and belongs to \(C(\Q)\).
Its class generates both quotients
\[
    C(\Q)/\varphi J(\Q)\ \simeq\
    \widehat{C(\Q)}/\varphi\widehat{J(\Q)}\ \simeq\ \Z/7\Z.
\]
\end{prop}
\begin{proof}
Since \(z_i-z_{i'}\in\ker\varphi\) and Galois permutes the \(z_i\), the images \(\varphi z_i\) coincide and are rational.
The Kummer map identifies the first quotient with \(\im\delta_\varphi\).
The description of \(W\) in Proposition~\ref{prop:W} gives two exact sequences
\[
    0\to V\to M\xrightarrow{\sum_i}\F_7\to0,\qquad
    0\to\F_7\one\to V\xrightarrow{\pi}W\to0.
\]
Let \(\partial:\F_7\to H^1(\Q,V)\) be the connecting map for the first sequence.
Lifting \(1\) to \(e_i\) gives
\[
    \pi(e_{\gamma i}-e_i)=w_{\gamma i,i}=\gamma z_i-z_i,
    \qquad \pi_*\partial(1)=\delta_\varphi(y).
\]
If this cocycle were a coboundary \(\gamma w-w\), the class of \(e_i\) in \(M/\F_7\one\) minus \(w\) would be invariant with coordinate sum \(1\).
The sum is well defined since \(7\mid14\).
Frobenius at \(83\) acts by a single \(14\)-cycle (Section~\ref{subsec:units}).
Invariance modulo constants forces the entries along the cycle to form a progression \(a+jb\), \(0\le j<14\), of sum \(14a+91b=0\) in \(\F_7\).
Thus \(\delta_\varphi(y)\ne0\).

To show that \(\delta_\varphi(y)\) generates the image, it suffices by exactness to lift each \(c\in\im\delta_\varphi\) to a class in \(H^1(\Q,V)\) mapping to zero in \(H^1(\Q,M)\).
We shall choose the lift unramified outside \(2,3,13\) and use \(\Cl(K)[7]=0\) to prove the vanishing.

Put \(\Sigma\defeq\{2,3,7,13,\infty\}\) and let \(G_\Sigma\) be the Galois group of the maximal extension of \(\Q\) unramified outside \(\Sigma\).
The action on \(E[13]\) is unramified outside \(\Sigma\), so \(M,V,W\) are \(G_\Sigma\)-modules.
By Corollary~\ref{cor:unramified} and inflation--restriction, \(c\) comes from \(H^1(G_\Sigma,W)\).
The second sequence puts the obstruction to lifting \(c\) in \(H^2(G_\Sigma,\F_7)\).

For \(q=2,3,13\), the group \((\Z/q^n\Z)^\times\) has no quotient of order seven.
Every character of order seven and \(7\)-power conductor factors through the cyclic group \((\Z/49\Z)^\times\).
By Kronecker--Weber, \(H^1(G_\Sigma,\F_7)=\F_7\chi\) for a character \(\chi\) of conductor \(49\).
Since \(7,\infty\in\Sigma\), the Euler characteristic formula for the trivial module \cite[I, Theorem~5.1]{milne} gives
\[
    1-\dim H^1(G_\Sigma,\F_7)+\dim H^2(G_\Sigma,\F_7)
    =\dim H^0(\mathbf R,\F_7)-1=0.
\]
Thus \(H^2(G_\Sigma,\F_7)=0\), and we obtain a lift \(\tilde c\in H^1(G_\Sigma,V)\).

It remains to remove any ramification of \(\tilde c\) at \(7\).
The action on \(V\) is unramified by good reduction of \(E\), and \(\loc_7 c\) is unramified by Corollary~\ref{cor:unramified}.
Since \(H^2(G_{\F_7},\F_7)=0\), the second sequence over the residue field gives an unramified local lift of \(\loc_7 c\).
Its difference from \(\loc_7\tilde c\) is the image of a character in \(H^1(\Q_7,\F_7)\).
By local class field theory,
\[
    H^1(\Q_7,\F_7)/H^1_{\mathrm{ur}}(\Q_7,\F_7)
    \simeq\operatorname{Hom}_{\mathrm{cont}}(\Z_7^\times,\F_7)
    \simeq\F_7,
\]
where \(H^1_{\mathrm{ur}}\) denotes the unramified subgroup.
The ramified character \(\loc_7\chi\) generates this quotient.
Adding a suitable multiple of \(\chi\one\) to \(\tilde c\) therefore makes it unramified at \(7\) without changing its image in \(H^1(G_\Sigma,W)\).

By Shapiro's lemma for \(M=\F_7^{\GQ/G_K}\), the image of the adjusted lift in \(H^1(\Q,M)\) corresponds to a character of \(G_K\).
For a cocycle \(h\) representing the inflated lift, this character is \(\sigma\mapsto h(\sigma)_{i_0}\), unramified outside \(2,3,13\).
At \(w\mid q\) above these primes, Table~\ref{tab:field} gives \(f_w\le2\) for \(q=2,3\) and \(f_w=1\) for \(q=13\).
The principal units are pro-\(q\) and \(7\nmid q^{f_w}-1\), so local class field theory excludes ramification at \(w\).
The character also vanishes on each real decomposition group, which has order two.
It therefore factors through \(\Cl(K)\) and vanishes by Computation~\ref{comp:units}.

By exactness the inflated lift belongs to \(\F_7\partial(1)\), so \(c\in\F_7\delta_\varphi(y)\).
This proves the assertion for rational points, and tensoring with \(\Z_7\) leaves the quotient of order seven unchanged.
\end{proof}

\subsection{A local criterion for lifting through \texorpdfstring{\(\psi\)}{psi}}

By \eqref{eq:d}, the obstruction to lifting \(b\in\widehat{J(k)}\) through \(\psi\) is \(d_k(b)\).
We compute this class by evaluation on the generators \(w_{ii'}\) of \(W\).
For \(k=\Q\) or \(\Q_7\), put \(L=k(E[13])\), so \(W\) is constant over \(L\).
Evaluation at \(w\in W\) sends \(a\in H^1(L,W^D)\) to \(\langle a,w\rangle\in H^1(L,\mu_7)=L^\times/L^{\times7}\).
We write this quotient additively.

Over \(k\) or \(L\), every rational class of degree zero has a rational divisor disjoint from the cusps.
Indeed, \(P_0\) gives a line bundle \(\mathcal L\) over the ground field representing the class \cite[\S1]{milne-jv}.
For large \(n\), \(\mathcal L(nP_0)\) is globally generated.
Over an infinite field we may choose a section \(s\) nonvanishing at every cusp and take \(D=\Div(s)-nP_0\).

\begin{lemma}\label{lem:eval}
There is a sign \(\nu\in\{1,-1\}\) such that for every degree-zero divisor \(D\) on \(X_L\) and all distinct \(i,i'\in I\),
\[
    \langle d_L([D]),w_{ii'}\rangle=\nu f_{ii'}(D),
\]
with evaluation as in Lemma~\ref{lem:cusps}.
Moreover, the map
\[
    H^1(k,W^D)\longrightarrow
    \prod_{i\ne i'}L^\times/L^{\times7},\qquad
    c\longmapsto\bigl(\langle c|_L,w_{ii'}\rangle\bigr)_{i\ne i'}
\]
is injective.
\end{lemma}
\begin{proof}
Since \(W\subseteq J[7]\), there is an isogeny \(h:C\to J\) with \(h\varphi=[7]\).
Dualizing gives \(\widehat\varphi\widehat h=[7]\) on \(J^\vee\).
By functoriality, the restriction \(\widehat h:J^\vee[7]\to W^D\) is Cartier dual to \(W\hookrightarrow J[7]\) \cite[proof of Proposition~6.14, diagram~(12)]{bps}.

Choose \(B\in J(\overline L)\) with \(7B=[D]\).
Then \(\widehat h(\lambda_J B)\) lifts \(\lambda_J[D]\) through \(\widehat\varphi\), so \(d_L([D])\) is represented by the cocycle
\[
    \gamma\longmapsto\widehat h\bigl(\lambda_J(\gamma B-B)\bigr).
\]
Evaluating at \(w\) gives the Weil pairing of \(w\) with \(\lambda_J(\gamma B-B)\).
By alternation of the pairing induced by \(\lambda_J\) and the identity \(\iota^*\lambda_J=[-1]\) for the Abel--Jacobi map \(\iota\) based at \(P_0\) \cite[Lemma~6.9 and Remark~6.10(c)]{milne-jv}, this agrees up to a common sign with pairing \(\gamma B-B\) against the divisor class \(w\) on \(X\).
For \(w=w_{ii'}\), we have \(\Div(f_{ii'})=7\cdot 2(D_i-D_{i'})\) by \eqref{eq:div}.
Apply \cite[Propositions~4.2 and~6.4]{bps} over \(L\) with \(n=7\), \(\Delta=\operatorname{Spec}L\) and divisor \(2(D_i-D_{i'})\) in Definition~6.2 of that paper.
This gives the formula when the supports are disjoint.
Otherwise move \(D\) in its class and use Lemma~\ref{lem:cusps}.

Finally, \(L/k\) is unramified above \(7\) by good reduction of \(E\), so \(\mu_7(L)=\{1\}\).
Thus \(W^D(L)=\operatorname{Hom}(W,\mu_7(L))=0\), and inflation--restriction gives
\[
    H^1(k,W^D)\hookrightarrow H^1(L,W^D)
    \simeq (L^\times/L^{\times7})^{12},
\]
where the isomorphism is evaluation on a basis of \(W\) chosen among the \(w_{ii'}\).
\end{proof}

We now give coordinates for the entire local Kummer image.
Fix an embedding \(\overline{\Q}\hookrightarrow\overline{\Q}_7\) and put \(L_0=\Q(E[13])\subseteq L=\Q_7(E[13])\).
The embeddings \(\iota_i:K\hookrightarrow L_0\) sending \(\alpha\) to \(\alpha_i\) induce maps \(R_7\to\OO_L\).
By \eqref{eq:decomposition}, reduction identifies \(\kk\) with the tuples in \(k_L^I\) satisfying \(u_{\mathrm{Fr}(i)}=u_i^7\), where \(k_L\) is the residue field of \(L\) and \(\mathrm{Fr}\) is arithmetic Frobenius.
Indeed, one entry in \(k_w\) determines the tuple on the orbit corresponding to \(w\).

Only differences of coordinates occur in the pairings.
Write \(\pi:\kk\to\mathcal R\defeq\kk/\F_7\one\) for the quotient of vector spaces, and put
\[
    N\defeq\widehat{J(\Q_7)},\qquad
    G_0\defeq\loc_7\bigl(\widehat{J(\Q)}\bigr)\subseteq N.
\]
Extend \(\ell_L\) to \(L^\times\) by \(\ell_L^*(a)=\ell_L(7^{-v_L(a)}a)\), with \(v_L(7)=1\).
As this extension kills seventh powers, we use it also on \(L^\times/L^{\times7}\).

\begin{lemma}\label{lem:kappa}
On degree-zero divisors over \(\Q_7\) disjoint from the cusps, the rule
\[
    \kappa([D])=\pi\bigl((\ell_L^*(t_i(D)))_{i\in I}\bigr)
\]
defines a homomorphism \(\kappa:N\to\mathcal R\) with
\(\ker\kappa=\ker d_{\Q_7}=\psi\widehat{C(\Q_7)}\).
\end{lemma}
\begin{proof}
The tuple satisfies the Frobenius condition by rationality of \(D\).
Discarding valuations loses no information on ratios.
Indeed, at each closed point \(R\) of \(D_L\), \eqref{eq:val} gives
\(v_R(t_i(R))\equiv v_R(t_{i'}(R))\pmod{14}\)
for the normalized valuation of \(L(R)\).
Norms multiply valuations by residue degrees, so \(v_L(t_i(D)/t_{i'}(D))\in14\Z\).
Each ratio is therefore a unit modulo seventh powers.

For \(u_i=\ell_L^*(t_i(D))\), Lemma~\ref{lem:eval} gives
\[
    \ell_L^*\bigl(\langle d_L([D]),w_{ii'}\rangle\bigr)=\nu(u_i-u_{i'}).
\]
By \eqref{eq:log} and injectivity in Lemma~\ref{lem:eval}, \(d_{\Q_7}([D])=0\) precisely when all \(u_i\) coincide.
Their common value is then fixed by Frobenius, so \(\pi(u)=0\).
The additive rule thus kills principal divisors and has kernel \(\ker d_{\Q_7}\) on \(J(\Q_7)\).
It factors through reduction modulo \(7J(\Q_7)\), so the same holds on completion by \eqref{eq:d}.
\end{proof}

\begin{prop}\label{prop:second}
Localization at \(7\) is injective on \(\im d_\Q\), and
\(\kappa(G_0)\subseteq\pi(\UU)\).
\end{prop}
\begin{proof}
Let \(c\in\im d_\Q\).
As \(d_\Q\) factors through \(J(\Q)/7J(\Q)\), we have \(c=d_\Q([D])\) for a rational divisor \(D\) of degree zero away from the cusps.
By Corollary~\ref{cor:unit}, for the same \(r_D,\varepsilon,h\) at every \(i\),
\[
    t_i(D)=r_D\iota_i(\varepsilon)\iota_i(h)^7,\qquad
    \kappa(\loc_7[D])=\pi(\ell(\varepsilon)).
\]
Indeed, \(\ell_L^*\) kills seventh powers and sends the rational factor to a constant in \(\F_7\).
This proves the inclusion.

If \(\loc_7 c=0\), Lemma~\ref{lem:kappa} gives \(\ell(\varepsilon)\in\F_7\one\).
It suffices to show that \(\varepsilon\in\Q^\times K^{\times7}\), for then all ratios of its conjugates are seventh powers and Lemma~\ref{lem:eval} gives \(c=0\).
By Computation~\ref{comp:units}, \(\ell\) is injective on global units modulo seventh powers and
\[
    \dim_{\F_7}\bigl(\ell(\OO_K^\times)\cap\F_7\one\bigr)=8-\dim_{\F_7}\UU.
\]
For \first, \third\ and \fourth\ this is zero, so \(\varepsilon\in\OO_K^{\times7}\).

For \second, \(13\) is totally ramified by Table~\ref{tab:field}.
Since \(\alpha\) is integral of norm \(13\), we have \((\alpha)^{14}=(13)\).
Hence
\[
    \varepsilon_0\defeq\alpha^{14}/13\in\OO_K^\times,\qquad
    \ell(\varepsilon_0)=14\ell(\alpha)-\ell_{\Q_7}(13)\one=5\one.
\]
Thus \(\ell(\varepsilon)=m\ell(\varepsilon_0)\) for some \(m\in\Z\), and injectivity modulo seventh powers gives
\[
    \varepsilon=\varepsilon_0^m\eta^7=13^{-m}(\alpha^{2m}\eta)^7
    \qquad(\eta\in\OO_K^\times),
\]
as required.
\end{proof}

\section{Local division by powers of 7}\label{sec:division}

By Lemma~\ref{lem:kappa}, \(d_{\Q_7}(m)\mapsto\kappa(m)\) identifies the two images.
We seek the image under \(\kappa\) of the saturation of \(G_0\) in \(N\),
\[
    \Gamma\defeq\{m\in N:7^am\in G_0\text{ for some }a\ge0\}.
\]
For \(a>0\), applying \(\kappa\) to \(7^am\) gives no information about \(\kappa(m)\).
Instead we first determine which \(m\) satisfy \(Zm\in G_0\).
The passage to arbitrary powers of \(7\) uses \(\kappa Z=0\) and finiteness of \(\Gamma/G_0\).

\subsection{Lifting through the two isogenies}

Retain the embedding and the field \(L=\Q_7(E[13])\) of Section~\ref{sec:global}.
Recall that \(z(n)=\sum_i n_i z_i\) for \(n\in\Z^I\).

\begin{lemma}\label{lem:lift}
If \(m\in N\) satisfies \(Zm\in G_0\), there exist \(b\in G_0\) and \(n\in\Z^I\) such that
\[
    m-b=z(n)\quad\text{in }\widehat{J(L)}.
\]
\end{lemma}
\begin{proof}
Choose \(x\in\widehat{J(\Q)}\) with \(\loc_7(x)=Zm\).
As \(Z=\psi\varphi\), \eqref{eq:d} gives \(\loc_7(d_\Q(x))=d_{\Q_7}(Zm)=0\), so \(d_\Q(x)=0\) by Proposition~\ref{prop:second}.
By \eqref{eq:d}, we have \(x=\psi v\) for some \(v\in\widehat{C(\Q)}\), whence
\[
    \psi(\loc_7(v)-\varphi m)=0.
\]
By Proposition~\ref{prop:isog} and its proof, the kernel of \(\psi\) on \(\widehat{C(\Q_7)}\) is \(W^D(\Q_7)=0\).
Thus \(\loc_7(v)=\varphi m\).

By Proposition~\ref{prop:first}, write \(v=\varphi b'+ky\) with \(b'\in\widehat{J(\Q)}\) and \(k\in\Z\).
Put \(b=\loc_7(b')\).
Since completion removes only prime-to-\(7\) torsion over both local fields, \(N\) embeds in \(\widehat{J(L)}\).
Over \(L\) we have
\[
    \varphi(m-b)=ky=k\varphi z_{i_0},\qquad
    m-b-kz_{i_0}\in W.
\]
The differences \(z_i-z_{i_0}\) generate \(W\), proving the lemma.
\end{proof}

\subsection{A linear constraint on Kummer classes}

In \eqref{eq:cusp-pair}, the factor \(13^{12(n_i-n_{i'})}\) contributes an element of \(\F_7\) after applying \(\ell_L\).
To remove this contribution while retaining the term involving \(\alpha\), define the \(\F_7\)-linear map
\[
    \Delta:\kk\longrightarrow\mathcal R,\qquad x\longmapsto\pi(x^7-x).
\]
We also write \(\Delta\) for the induced endomorphism of \(\mathcal R\).
For \(x=(x_i)_{i\in I}\) we have
\begin{equation}\label{eq:delta}
    \Delta x=0\quad\Longleftrightarrow\quad
    x_i-x_{i'}\in\F_7\quad\text{for all }i,i'.
\end{equation}
Indeed, the differences are fixed by Frobenius precisely when the \(x_i^7-x_i\) coincide.
As Frobenius permutes the coordinates, their common value then lies in \(\F_7\).

For \first\ and \fourth\ a factor \(\F_7\) forces this common value to be zero.
In the two inert cases it can be nonzero, since \(1\) has trace zero in \(\F_{7^{14}}/\F_7\) and hence is of the form \(x^7-x\).

Put \(u_\alpha=\ell(\alpha)\) and \(c_0=\ell_{\Q_7}(13)=2\).

\begin{lemma}\label{lem:delta}
Suppose \(z(n)\in J(\Q_7)\) and put \(k=\sum_i n_i\).
For any \(u\in\kk\) with \(\pi(u)=\kappa(z(n))\) we have
\begin{equation}\label{eq:pairlog}
    u_i-u_{i'}=12\bigl(c_0(n_i-n_{i'})-k(u_{\alpha,i}-u_{\alpha,i'})\bigr).
\end{equation}
In particular, \(\Delta\kappa(z(n))=-12k\Delta u_\alpha\).
\end{lemma}
\begin{proof}
Choose a degree-zero divisor \(D\) over \(\Q_7\) representing \(z(n)\) away from the cusps, as in Section~\ref{sec:global}.
Over \(L\) it is linearly equivalent to \(2\sum_i n_i(D_i-6P_0)\), so Lemma~\ref{lem:cusps} gives the same evaluations on both divisors.
Taking \(\ell_L^*\) in \eqref{eq:cusp-pair} gives \eqref{eq:pairlog} by Lemma~\ref{lem:kappa}.
Now apply \eqref{eq:delta} to \(u+12k u_\alpha\).
\end{proof}

To bound \(\Delta\kappa(\Gamma)\) we will use the space
\[
    \mathcal S\defeq\Delta\UU+\F_7\Delta u_\alpha\subseteq\mathcal R
\]
suggested by Proposition~\ref{prop:second} and Lemma~\ref{lem:delta}.
We compare it with the tangent at each center \(P_*\) in Table~\ref{tab:centers}.
Put \(t_*\defeq t(P_*)\) and \(j_*\defeq j(P_*)\).
Since \(j_*\) reduces to \(1,2\) or \(3\), Lemma~\ref{lem:fiber} gives \(F'(t_*)-j_*\in R_7^\times\).
The change in \(t\) when \(j_*\) increases by \(7\) is given by \eqref{eq:step}.
In view of \(\ell(1+7a)=-\bar a\), put
\[
    \tau_*\defeq -(F'(t_*)-j_*)^{-1}\bmod7\quad\text{in }\kk.
\]

\begin{comp}\label{comp:tangent}
For each of the four curves,
\[
    \ker(\Delta|_{\UU})=\F_7\one,\qquad \Delta u_\alpha\notin\Delta\UU.
\]
For each of the six centers, \(\Delta\tau_*\notin\mathcal S\).
\end{comp}
\begin{proof}[Verification]
Put \(r=\dim\UU\) and take the first \(r-1\) units of Computation~\ref{comp:units}.
In the basis given by the images of \(\bar\alpha,\ldots,\bar\alpha^{13}\) in \(\kk/\F_7\one\), form the matrix
\[
    \bigl(\Delta\ell(\varepsilon_1)\ \cdots\ \Delta\ell(\varepsilon_{r-1})\mid\Delta u_\alpha\mid\Delta\tau_*\bigr).
\]
For \(t_*\) use the coordinates verified in Computation~\ref{comp:sieve}.
On rows \(1\) through \(r+2\) except row \(5\), the script \fref{independent/minors.gp} in~\cite{code} gives the determinants
\[
    5,\quad6,\quad2,\quad3,\quad4,\quad3
    \qquad\text{in }\F_7
\]
in the order of Table~\ref{tab:centers}.
Thus all \(r+1\) columns are independent.
Since \(\Delta\) kills \(\F_7\one\subset\UU\), the first \(r-1\) columns span \(\Delta\UU\) and \(\ker(\Delta|_{\UU})=\F_7\one\).
The next column enlarges the span to \(\mathcal S\), and the last lies outside it.
\end{proof}

\pagebreak[3]
\begin{prop}\label{prop:division}
The maps induced by \(n\mapsto z(n)\) and by \(\kappa\) give isomorphisms
\[
    (M/\F_7\one)^{\mathrm{Fr}}
      \xrightarrow{\ \sim\ }\ker(Z:N/G_0\to N/G_0)
      \xrightarrow{\ \sim\ } \kappa(\Gamma)/\kappa(G_0).
\]
The dimensions over \(\F_7\) are \(2,1,1,4\) in the order of Table~\ref{tab:field}.
In particular, \(\kappa(\Gamma)=\kappa(\{m\in N:7m\in G_0\})\).
Moreover,
\[
    \Delta\kappa(\Gamma)=
    \begin{cases}
        \Delta\kappa(G_0)\oplus\F_7\Delta u_\alpha & \text{for \first\ and \fourth},\\
        \Delta\kappa(G_0) & \text{for \second\ and \third}.
    \end{cases}
\]
In all four cases \(\Delta\kappa(\Gamma)\subseteq\mathcal S\).
\end{prop}
\begin{proof}
Write \(B=(M/\F_7\one)^{\mathrm{Fr}}\) and let \([n]\) denote the class of \(n\in\Z^I\) modulo \(7\) and constants.
Since the coordinates of \(\mathrm{Fr}\,n-n\) sum to zero, Proposition~\ref{prop:W} gives
\[
    \mathrm{Fr}\,z(n)-z(n)=z(\mathrm{Fr}\,n-n)=0
    \quad\Longleftrightarrow\quad [n]\in B.
\]
This is equivalent to \(z(n)\in J(\Q_7)\) since \(L/\Q_7\) is unramified.
If \(z(n)\) lies in \(N\) after completion, Frobenius fixes its image, and the difference on the left lies in \(W\), on which completion is injective.

All \(7z_i\) coincide and are rational over \(\Q\).
The relation \(\sum_i w_{ii_0}=0\) gives \(\sum_i z_i=14z_{i_0}\).
Changing the lift of \([n]\) therefore changes \(z(n)\) by a global point.
As \(Zz_i=\psi y\) is rational, the first map is well defined.
It is surjective by Lemma~\ref{lem:lift}, so the kernel of \(Z\) on \(N/G_0\) is killed by \(7\) and lies in \(A\defeq\Gamma/G_0\).

To prove injectivity of the composite, suppose \(\kappa(z(n))\in\kappa(G_0)\).
Choose \(u\in\UU\) lifting this value by Proposition~\ref{prop:second}.
Lemma~\ref{lem:delta} gives \(\Delta u=-12k\Delta u_\alpha\), where \(k=\sum_i n_i\).
Computation~\ref{comp:tangent} forces \(7\mid k\) and then \(u\in\F_7\one\).
As \(12c_0\ne0\) in \(\F_7\), \eqref{eq:pairlog} gives \([n]=0\).

The torsion subgroup \(A\) of the finitely generated \(\Z_7\)-module \(N/G_0\) is finite.
As \(Z\) is defined over \(\Q\), it acts on \(A\), and \(\kappa Z=0\) by Lemma~\ref{lem:kappa}.
The induced map \(A\to\kappa(\Gamma)/\kappa(G_0)\) factors through \(A/ZA\) and is injective on \(\ker(Z|_A)\), giving
\[
    \#\ker(Z|_A)\le \#\bigl(\kappa(\Gamma)/\kappa(G_0)\bigr)
    \le \#(A/ZA)=\#\ker(Z|_A).
\]
This proves both isomorphisms.
Every class in \(\kappa(\Gamma)\) is therefore \(\kappa(z(n)+b)\) with \([n]\in B\) and \(b\in G_0\).
As \(\kappa\) factors modulo \(7\), we may take \(b\) to come from \(J(\Q)\).
Then \(7(z(n)+b)\) also comes from \(J(\Q)\).
This proves the assertion about one division.

It remains to count dimensions and apply \(\Delta\).
The condition \([n]\in B\) says that \(n_{\mathrm{Fr}(i)}-n_i\) is constant modulo \(7\).
For \first\ and \fourth, a fixed line forces this constant to vanish.
The dimension is the number of orbits minus one, namely \(2\) and \(4\).
Taking \(n\) to be the basis vector of a fixed line gives \(k=1\).
By Lemma~\ref{lem:delta} this supplies the extra line \(\F_7\Delta u_\alpha\), disjoint from \(\Delta\UU\) by Computation~\ref{comp:tangent}.

For \second\ and \third\ there is one \(14\)-cycle.
The entries form an arithmetic progression modulo \(7\) with arbitrary common difference.
This gives dimension one modulo constants and \(7\mid k\), as in Proposition~\ref{prop:first}.
Lemma~\ref{lem:delta} now gives \(\Delta\kappa(z(n))=0\).
\end{proof}

\section{Rational points and primitive solutions}\label{sec:finish}

\begin{prop}\label{prop:deep}
Let \(P_*\) be a center in Table~\ref{tab:centers} and \(X=X_E(13)\) the corresponding twist.
Then \(\mathcal D(P_*)\cap X(\Q)=\{P_*\}\).
\end{prop}
\begin{proof}
As \(j_*\) reduces to \(1,2\) or \(3\), the \(j\)-map is étale at the reduction of \(P_*\) by Lemma~\ref{lem:good}.
Both residue fields are \(\F_7\), so the completed local rings are isomorphic.
Write \(P(s)\) for the unique point of the disk with \(j=j_*+s\), for \(s\in7\Z_7\).
The Abel--Jacobi map \(P(s)\mapsto x(s)=[P(s)-P_*]\) extends over \(\Z_7\) by the Néron mapping property.
Put \(J_r=J_r(\Q_7)\), so \(x(s)\in J_1\subseteq N\), the inclusion following from the pro-\(7\) filtration.

For \(s\ne0\), write \(s=7^nv\) with \(n\ge1\) and \(v\in\Z_7^\times\).
In the formal parameters of Lemma~\ref{lem:formal} we have an integral expansion \(Y(x(s))=\xi s+O(s^2)\) with \(\xi\in\Z_7^{\dim J}\).
Here \(2n\ge n+1\), including for \(n=1\).
Thus \(x(s)\in J_n\) and \(Y(x(s))\equiv7^nv\xi\pmod{7^{n+1}}\).
Repeated application of \eqref{eq:formal} gives a unique \(m\in J_1\) with \(7^{n-1}m=x(s)\) and
\[
    Y(m)/7\equiv Y(x(s))/7^n\equiv v\xi\equiv vY(x(7))/7\pmod7.
\]
On \(J_1/J_2\) the group law is additive in \(Y\bmod49\), so \(m\equiv v x(7)\pmod{J_2}\).
As \(J_2=7J_1\), this gives \(\kappa(m)=\bar v\,\kappa(x(7))\).

Over \(\OO_L\), retaining a line commutes with reduction as in Section~\ref{subsec:disks}, so \(t_i(P(7))\equiv t_i(P_*)\pmod7\).
Applying \eqref{eq:step} with \(a=1\) gives \(\ell_L(t_i(P(7))/t_i(P_*))=\tau_{*,i}\) for every \(i\).
Hence \(\kappa(m)=\bar v\,\pi(\tau_*)\) by Lemma~\ref{lem:kappa}.

If \(P(s)\in X(\Q)\), then \(7^{n-1}m=x(s)\in G_0\) and \(m\in\Gamma\).
Proposition~\ref{prop:division} gives \(\bar v\Delta\tau_*\in\mathcal S\).
As \(\bar v\ne0\), this contradicts Computation~\ref{comp:tangent}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curves}]
The six centers are rational by construction.
Proposition~\ref{prop:exterior} covers \(X(\Q)\) by their residue disks, and Proposition~\ref{prop:deep} gives uniqueness in each disk.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \((a,b,c)\) be a non-trivial primitive solution of \(x^2+y^3=z^{13}\).
Any prime dividing two of \(a,b,c\) divides the third, so \(a,b,c\) are pairwise coprime.
The associated Frey--Hellegouarch curve \cite[\S2]{fns} is
\[
    E_F:\quad y^2=x^3+3bx-2a,\qquad
    \Delta_F=-1728c^{13},\qquad j(E_F)=1728b^3/c^{13}.
\]
Since \(ab\ne0\), we have \(j(E_F)\ne0,1728\).

Freitas, Naskręcki and Stoll \cite[Lemmas~8.1 and~8.2]{fns} prove that \(E_F[13]\) is irreducible and give, for some \(E\) in Table~\ref{tab:reference-curves} and a quadratic twist of \(E_F\), a symplectic \(\GQ\)-isomorphism
\[
    \eta:E[13]\xrightarrow{\sim} E_F^{(d)}[13],\qquad
    E_F^{(d)}:\quad y^2=x^3+3bd^2x-2ad^3.
\]
By the convention of \cite[\S4]{fns}, the pairing multiplier is a square \(u^2\in\F_{13}^\times\), so we replace \(\eta\) by \(u^{-1}\eta\) to preserve the Weil pairing.
Thus \(P=(E_F^{(d)},\eta)\in X_E(13)(\Q)\) and \(j(P)=1728b^3/c^{13}\).
Theorem~\ref{thm:curves} puts \(j(P)\) in Table~\ref{tab:centers}.
As \(81j(P)\in\Z\) and \(\gcd(b,c)=1\), we have \(|c|^{13}\mid81\cdot1728=2^6\cdot3^7\).
Hence \(|c|=1\) and \(j(P)/1728\in\Z\).
Only \(j(P)=-13824\) in Table~\ref{tab:centers} satisfies this condition.
Then \(b^3=-8c^{13}\) and \(a^2=9c^{13}>0\), so \(c=1\), \(b=-2\) and \(a=\pm3\).
Both triples solve the equation.
For \(a=\pm3\) the twist by \(d=\mp2\) gives the model of \third\ in Table~\ref{tab:reference-curves}.
\end{proof}

\bibliographystyle{plain}
\bibliography{reference}

\end{document}